\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Strict Log-Concavity, Derivative Zeros, and Periodic Tail Asymptotics of the Limiting Quicksort Density},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\newcommand{\re}{\operatorname{Re}}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\file}[1]{\texttt{#1}}
\allowdisplaybreaks
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\title{Strict Log-Concavity, Derivative Zeros, and\\
Periodic Tail Asymptotics of the Limiting\\Quicksort Density}
\author{Christopher D. Long}
\date{8 December 2026}
\begin{document}
\maketitle
\begin{abstract}
The limiting density of the centered Quicksort comparison count divided by the input size has strictly negative logarithmic curvature everywhere. This answers the unimodality and log-concavity questions of Fill and Janson. We count all real zeros of the first eight derivatives. The first seven have the minimum possible number, while the eighth has ten simple zeros. We also obtain multiplicative equivalents for both tails. On the left, the double logarithm of the reciprocal density has a nonconstant periodic correction with least period $2\log 2-1$, ruling out a constant in a formal asymptotic prediction of Knessl and Szpankowski. The proof combines Fourier inversion under exponential tilting, a stopped splitting tree, a delay equation and rigorous interval computations.
\end{abstract}

\section{The shape questions}\label{sec:shape}
In their study of the limiting Quicksort density, Fill and Janson
\cite[Remark~1.1(b)]{fj} asked whether the density is unimodal, whether it is log-concave and how often its derivatives change sign. The first two questions were motivated by the numerical density in Tan and Hadjicostas \cite[Fig.~4]{tan}. A plot can locate a plausible peak, but it gives little information about the second derivative of the logarithm where the density is extremely small.

Let $X_n$ count the key comparisons in Quicksort \cite{Hoare} on $n$ distinct keys, with a fresh uniform pivot at each call and one comparison of the pivot with each other key in the sublist. By R\'egnier \cite[Theorem~1]{Reg} and R\"osler \cite[Theorem~3.1]{Ros}, $(X_n-\E X_n)/n$ converges in law to a random variable $Z$. Its distribution solves
\[
 Z\stackrel d=UZ_1+(1-U)Z_2+g(U),\qquad
 g(u)=1+2u\log u+2(1-u)\log(1-u),
\]
where $Z_1,Z_2$ are independent copies of $Z$ and $U$ is independent and uniform on $(0,1)$. All logarithms are natural. This is the unique centered finite-variance solution, and it has all real exponential moments \cite[Theorems~2.1 and 4.2]{Ros}. Fill and Janson \cite[Theorem~3.1 and Corollary~4.2]{fj} showed that its density $f$ is a strictly positive Schwartz function. Zacharovas \cite[Theorem~1 and Corollary~2]{Zacharovas} proved exponential decay of the characteristic function and analyticity of $f$ in a strip.

\begin{theorem}\label{th:shape}
For every real $x$,
\[
 f(x)f''(x)-f'(x)^2<0 .
\]
There is one mode $x_*\in(-0.2717,-0.2716)$. The derivative is strictly positive to its left and strictly negative to its right.
\end{theorem}

\paragraph{The first excess sign changes.}
Any positive Schwartz density has at least $k$ sign changes of its $k$th derivative, by repeated use of the mean value theorem. Equality at every order is the strict bell-shape property \cite[Section~1]{bell}. For Quicksort, the excess over $k$ tends to infinity, and an earlier moment test gives at least thirteen changes at order eleven \cite[Theorem~1]{roots}. Theorem~\ref{th:zeros} identifies the first exception. The counts at orders one through eight are $1,2,3,4,5,6,7,10$. We prove that every one of these zeros is simple and give much narrower enclosures of the mode and its height.

\paragraph{The two tails.}
The contrast between the tails is already visible in the bounds of Janson \cite[Theorem~1.1]{J} and Fill and Hung \cite[Theorems~1.1 and 1.2]{fhleft}. Put $b=2-1/\log 2$. On the left, for $h(x)=f(-x)$ or $h(x)=\Pr(Z\le-x)$, the earlier result \cite[Theorem~2]{left} gives
\[
 \log[-\log h(x)]=x/b+P(x)+o(1)
\]
with a common periodic function $P$. A constant $P$ would agree with the formal prediction of Knessl and Szpankowski \cite{ks}. We prove that $P$ is smooth and nonconstant, identify its least period and recover the multiplicative factors lost on the double-logarithmic scale (Theorem~\ref{th:osc}). On the right we obtain the corrected saddle-point equivalents discussed by Fill and Hung \cite[Remarks~1.4 and 2.2]{fh}. In particular, the two derivative predictions in \cite[Remark~1.3(b)]{fhleft} have different outcomes. Equation (1.8) there needs a periodic term, whereas (1.9) holds as stated.

\subsection{A tilted inversion test}
Write $\psi(z)=\E e^{zZ}$, $K(t)=\log\psi(t)$ and $\mu(t)=K'(t)$ for real $t$. Then $\psi$ is entire, $K''>0$ and $\mu$ maps $\R$ onto $\R$ by convexity and full support. To prove Theorem~\ref{th:shape}, set
\[
 C(t,y)=\psi(t+\ii y)/\psi(t),\qquad
 I(t,x)=\int_0^\infty y^2\re\{e^{-\ii xy}C(t,y)\}\dd y .
\]
It suffices for each $x$ to find one $t$ with $I(t,x)>0$ and absolute convergence. Keeping $t$ fixed when differentiating, $p_t(x)=e^{tx-K(t)}f(x)$ has $p_t''(x)=-I(t,x)/\pi$ by Fourier inversion. Hence
\[
 (\log f)''(x)=(\log p_t)''(x)=p_t''(x)/p_t(x)-(p_t'(x)/p_t(x))^2<0 .
\]
A positive integrable density with strictly decreasing logarithmic derivative has the stated unique mode. Sections~\ref{sec:left}--\ref{sec:finite} prove Theorem~\ref{th:shape} independently of the later results. The proof covers $x<\mu(-64)$ in Section~\ref{sec:left} and $x>\mu(6.5)$ in Section~\ref{sec:right}, using $x=\mu(t)$. In the middle we allow $x$ to vary over intervals at fixed $t$.

\paragraph{Organization of the finite checks.}
All terminating decimals in inequalities specify rational constants. Section~\ref{sec:finite} gives the procedure for enclosing $\psi$ on bounded sets. We list the tests where they are used. The verifier \cite{code} is part of the proof. The directory \file{verify/} contains the scripts for these tests. The entire calculation can be run with \file{bash verify/run.sh}. No tail equivalent or numerical fit is used to establish the curvature sign. Section~\ref{sec:orders} adds an independent inversion on a compact interval. Section~\ref{sec:dual} uses a second exponential family to study the left tail. Section~\ref{sec:extensions} gives the right-tail argument and extensions.

\section{Negative tilts}\label{sec:left}
Write $s=-t>0$, $k(s)=K(-s)$, and $V(s)=k''(s)$. Under this tilt the two child tilts are $-su$ and $-s(1-u)$. The split density is proportional to
\[
 A(su)A(s(1-u)),\qquad A(v)=\psi(-v)v^{-2v},\quad A(0)=1.
\]
In particular $A(s)=e^{-s}(A*A)(s)/s$ on the positive half-line. Define $B=-\log A$.
The program \file{cert.py} verifies the following real-axis bounds.
\begin{align}
 sV(s)&<.583 &&(0<s\le64),\notag\\
 .522<sV(s)&<.552 &&(16\le s\le64),\label{eq:v}\\
 sV(s)&<.583-1.15/s &&(26\le s\le64).\notag
\end{align}

\subsection{An upper bound on the tilted variance}
We show that the last bound in \eqref{eq:v} persists for $s>64$. At a first contact, put $c=1.417$. For $0<r<s$, $B''(r)=2/r-V(r)\ge c/r$ and
\[
 B''(r)\ge c/(r-\delta(r)),\qquad
 \delta(r)=
 \begin{cases}0&r<16,\\ .32&16\le r<26,\\ .785&r\ge26.\end{cases}
\]
Indeed $1.15/(c+1.15/26)>.785$, and $1.448(1-.32/16)>c$.
For $R$ with density proportional to $A(r)A(s-r)$ on $(0,s)$,
\begin{equation}\label{eq:bl}
 B''(s)\ \ge\
 \E\frac{B''(R)B''(s-R)}{B''(R)+B''(s-R)}-\frac1{s^2}.
\end{equation}
We give the one-dimensional Brascamp--Lieb argument \cite{bl} with the endpoint justification needed here. First replace $B(r)$ in the convolution by $b(r)=B(r)+\varepsilon/r$ on $r>0$. For fixed $s$ differentiate the negative logarithm of the convolution twice. This gives the expectation of $b''(s-R)$ less the variance of $b'(s-R)$ under the modified density. For a law proportional to $e^{-W}$ on an interval with $W''>0$, the variance of $h$ is at most $\E(h'^2/W'')$. On a compact subinterval, center $h$, solve $j'-W'j=h$ with $j=0$ at both ends, and integrate by parts to obtain
$\E h^2=-\E jh'$ and $\E h^2=\E(j'^2+W''j^2)$. Cauchy--Schwarz and exhaustion give the assertion. Apply it to $W=b(r)+b(s-r)$ and $h=b'(s-r)$. As $\varepsilon\downarrow0$ the convolution and its first two derivatives converge at $s$. To see this, split it as twice the integral on $(0,s/2)$ so that derivatives under the integral act away from zero. Fatou's lemma gives the lower bound for the convolution. The term $-1/s^2$ comes from $\log s$.

The density of $R$ is symmetric about $s/2$ and its negative log has second derivative at least $4c/s$. Consequently $|R-s/2|$ is stochastically bounded by $|N(0,s/(4c))|$, by a decreasing density ratio on the positive half-axis. Thus
\[
 \Pr(\min(R,s-R)<26)<.08,\qquad
 \Pr(\min(R,s-R)<16)<.000003 .
\]
These bounds follow at $s=64$ by the normal integral (or the alternating series for the error function), and the standardized distances increase. It follows that
$\E[\delta(R)+\delta(s-R)]\ge1.57-.465(.08)-.32(.000003)>1.532$.
The right side of \eqref{eq:bl} is therefore at least
$c/s+(1.532c-1)/s^2>c/s+1.15/s^2$,
a contradiction. This also proves the normal domination for every $s\ge64$.

\subsection{A bound at high frequencies}
Put $h_s(y)=(1+y^2/(42+19s))^{-5}$. The finite checks give
\[
 |C(-s,y)|\le h_s(y)\qquad(0\le s\le64,\ 0\le y\le24).
\]
This continues to hold for all $y\ge0$ when $s\le64$, and for $y\ge.84 s$ when $s>64$. In fact, set $X=y^2/(42+19s)$, $r=42/(42+19s)$, $v=1-u$ and
\[
 P(X,r,u)=\left(\frac{1+X}{(1+X u^2/(u+rv))(1+X v^2/(v+ru))}\right)^5.
\]
The new region has $X\ge.45$, $r\le\min(1,42X/576)$. The uniform integral of $P$ is strictly less than one there, as checked below. Moreover $P-1$ is positive near the endpoints and negative in the middle, since its sign in the interior is the sign of $r(1+r)-Xuv$. The tilted split density increases towards the middle by convexity of $B$, so its integral of $P$ is also less than one. Taking absolute values in the recursion proves the claim by first contact along each ray $(s,y)\mapsto(\lambda s,\lambda y)$, including $s=0$. Both children are on the same ray, and the starting rectangle is closed.

Here and below \file{ratio.py} checks the required uniform integrals. For an $X$-interval $[x,z]$ take the largest allowed $r$ using $z$. Split $[0,1/2]$ equally. Let $m,n$ be lower bounds on the two fractions multiplying $X$ in the denominator, obtained by taking the minimum $u$ and minimum $v$ on each piece. A lower bound for $P^{-1/5}$ is
\[
 \min_{w=x,z}\frac{1+(m+n)w}{1+w}+\frac{mnx^2}{1+x}.
\]
For $X\ge128$ use $n(1+128m)$. The program subdivides the bounded $X$-intervals until the upper sums suffice. For $X\ge576/42$ it uses the stronger bounds for $r=1$ in Section~\ref{sec:posfinite}.

\subsection{Stopping and retaining the phase}
For $16\le r\le64$, $0\le b\le.84$, \file{cert.py} gives for the centered characteristic function $L=e^{-\ii br\mu(-r)} C(-r,br)$
\begin{equation}\label{eq:leaf}
 e^{-.282 b^2r}\le |L|\le e^{-.231 b^2 r},\qquad
 |\arg L|\le .1 b^3r .
\end{equation}
As in the stopped recursion of \cite[Section~3]{left}, start with mass $s>64$ and split according to the tilted laws until each mass is at most 64. The tree is finite almost surely. Indeed the split is more central than uniform, so the expected sum of squared masses still active after $j$ generations is at most $s^2(2/3)^j$. Iterating the conditional recursion is justified first at bounded depth and then by this probability estimate. Conditional on the tree, $sZ$ under tilt $-s$ is a shift plus independent $rZ_r$ over the leaves, with $Z_r$ tilted by $-r$.

Let $B_0$ be the total mass in leaves below 16. Then
\begin{equation}\label{eq:bad}
 \E e^{.164B_0}\le e^{.000003(s-32)}.
\end{equation}
For the induction assign factor one to leaves in $[16,64]$, factor $e^{.164r}$ to smaller leaves, and the proposed bound to internal nodes. If both children have mass at least 16, the sum of their positive parts $(r-32)_+$ is at most $s-48$ (also if both are below 32). On the exceptional event the product divided by the proposed bound is at most $e^{.164\cdot16}$. Its probability is below $.000003$. Thus the mean ratio is at most $e^{-.000048}+.000003 e^{2.624}<1$. Truncating with factor one at active nodes and using Fatou proves \eqref{eq:bad}.

Condition also on the draws in the small leaves. Write $M$ for the resulting conditional mean of $s(Z-\mu(-s))$. By total variance, Jensen and \eqref{eq:v}--\eqref{eq:bad},
\[
 \E M^2\le .583s-.522(s-\E B_0)<.062s .
\]
At $y=bs$ put $q=b\sqrt{s}$. The conditional centered characteristic function has modulus between $e^{-.282 q^2}$ and $e^{-.231q^2} e^{.231b^2B_0}$, and an argument of the form $bM+\theta$ with $|\theta|\le .1q^3/\sqrt{s}$. Use $1-\cos w\le w^2/2$ on the part of the modulus up to $e^{-.231 q^2}$ and $1-\cos w\le2$ on the excess. By convexity of the log moment generating function in \eqref{eq:bad}, the real part after averaging is at least
\[
 e^{-.282 q^2}
 -\tfrac12 e^{-.231q^2}\big(\sqrt{.062}\,q+.1q^3/8\big)^2
 -2e^{-.231q^2}\big(e^{.000005 q^2}-1\big).
\]
Integrate against $q^2\dd q$ up to $.84\sqrt{s}$. The first term gives more than $2.95$, the losses extended to infinity are below $2.02$ and $.001$, by Gaussian integration. Above that cutoff the integral of $q^2 h_s(q\sqrt{s})$ is below $.20$. Indeed the cutoff increases and the integrand decreases with $s$. At 64, bound the function $h_s$ from its value at the cutoff by a power with exponent $-10X/(1+X)$ evaluated there, using concavity of its log in $\log y$. This proves $I(-s,\mu(-s))>0$.

\section{A contour bound for positive tilts}\label{sec:posfinite}
For $t>0$ let $m(t)=2e^t/t$, $a=t/2$, $z=t+\ii y$ with $y\ge0$, and $F(z)=z^{2z}\psi(z)$, using the principal logarithm and $F(0)=1$. Then
\begin{equation}\label{eq:conv}
 F(z)=\frac{e^z}{z}\int_0^z F(v)F(z-v)\dd v .
\end{equation}
On the straight segment this is just the recursion. Use instead the polygonal path through $a$ and $a+\ii y$. Deformation is valid by continuity at the endpoints and analyticity in the interior. Define
\[
 W_t(v)=F(v)F(t-v)/F(t),\qquad
 Q_z(v)=(z-v)^{2(z-v)}z^{-2z}.
\]
Then $m(t) W_t(v)\dd v$ is a probability measure on $[0,a]$. On the horizontal segment $|Q_z(v)|\le Q_t(v)$, by integrating $-2(1+\log|z-v|)$ in $v$. On the vertical segment the modulus of the product of the two complex powers divided by $|z^{2z}|$ is at most $4^{-t}$, since $\re[(a+\ii r)\log(a+\ii r)]$ is concave in $r$ and the maximum is at $r=y/2$. Thus, with $\alpha=2\log2-1$,
\begin{align}
 |C(t,y)|\le{}&\frac{t}{|z|}\int_0^a m(t)W_t(v)|C(t-v,y)|\dd v\notag\\
 &+\frac{\exp(-\alpha t+2K(a)-K(t))}{|z|}
 \int_0^y |C(a,r)C(a,y-r)|\dd r .\label{eq:horizontal}
\end{align}
Write $h=h_0$. The integral divided by $y h(y)$ with both factors replaced by $h$ is $\int_0^1 P(y^2/42,1,u)\dd u$. For $y\ge Y$ its upper bounds $H(Y)$, used also at $Y=0$, are
\[
\begin{array}{c|rrrrrrrrr}
Y&0&11&12.5&13.75&15.25&17.5&19.5&21.25&22.75\\ \hline
H&3&2.91&2.66&2.37&2.04&1.57&1.24&1.01&.87
\end{array}
\]
These are the other tests in \file{ratio.py}.

\subsection{A finite recursion for the omitted high frequencies}
Let $Y(t)$ be the following decreasing step function, with each entry giving the value up to and including the indicated right endpoint. Extend by the last value thereafter.
\[
\begin{array}{c|rrrrrrrrrr}
t&.5&1&1.5&2&2.5&2.75&3&3.25&3.5&3.75\\ \hline
Y&22.75&21.25&19.5&17.5&15.25&13.75&12.5&10.75&9&7.5\\[2pt]
t&4&4.25&4.5&4.75&5&5.5&5.75&6&6.25&6.5\\ \hline
Y&6.5&5.25&4.375&4.125&3.875&3.375&3&2.625&2.25&1.875
\end{array}
\]
Partition $[0,6.5]$ into blocks $[T,T+\Delta]$ of width $\Delta=1/128$, indexed by $i=T/\Delta$ from zero. We construct $D_i\le1$ such that throughout each block
\begin{equation}\label{eq:D}
 |C(t,y)|\le h(y)\quad(y\ge0),\qquad
 |C(t,y)|\le D_i h(y)\quad(y\ge Y(2t)).
\end{equation}
At a jump an endpoint bound from the appropriate side suffices, and bounds valid up to an endpoint extend to it by continuity. For $y\le Y(T+\Delta)$ the required estimates are direct rectangle tests in \file{cert.py}, using the smallest applicable $D_i$ in each tested subrectangle. The larger real intervals used to build the interpolation polynomials have all the block boundaries among their endpoints or internal dyadic subdivisions.

Here are the remaining checks in \file{bounds.py}. Put $Y_*=Y(T+\Delta)$ and let $H_*$ be the bound in the table at the greatest listed threshold at most $Y_*$. Use
\[
 c_*=\frac{T+\Delta}{\sqrt{(T+\Delta)^2+Y_*^2}},\qquad
 R_*=H_* \exp\{- .386T+K(\lfloor i/2\rfloor\Delta)
     +K(\lceil i/2\rceil\Delta)-K(T)\}.
\]
The exponential coefficient in \eqref{eq:horizontal} is decreasing by convexity. For $T<2$ we take $D_i=1$ and check $c_*+R_*<1$. The estimate for $t=0$ already follows from the negative side. For a rigorous continuation on this initial strip we argue by first contact in frequency. On a bounded $y$-range the strict inequality excludes first contact for $y\ge Y_*$ by \eqref{eq:horizontal}, since horizontal arguments have the same frequency and vertical ones have smaller frequencies. More explicitly, if a violation exists, take the infimum of violating frequencies over the compact strip. At that frequency all values satisfy the bounds, and a limit of violating points must have equality in the high-frequency region of some closed block, contradicting the strict inequality.

For $T\ge2$ the vertical child is already covered. On the horizontal segment, $Y(2(t-v))\le Y_*$ for interior $t$ of the block and $0\le v\le a$. Put $N=\lfloor i/2\rfloor$, $d_j=\max_{0\le l\le j}D_{i-1-l}$ for $0\le j\le N$. For $j\Delta\le v<(j+1)\Delta$, the earlier blocks contribute a multiplier at most $d_j$. For a point still in the current block include the candidate $D_i$ in the maximum. Define
\[
 w_j=\Delta m(T+\Delta)W_T(j\Delta),\qquad
 P_j=\min\left(1,\frac{i+1-2N}{2}w_N+
               \sum_{l=j}^{N-1}\frac{w_l+w_{l+1}}2\right).
\]
This bounds the probability of $v\ge j\Delta$. Indeed $\log F$ is convex on the real axis to the right of zero. Hence $W_t(v)$ decreases in $t$ at fixed $v$, decreases towards the midpoint in $v$, and is convex in $v$. Use trapezoids up to $N\Delta$ and monotonicity on the remainder. The code constructs dyadic $D_i$ and verifies
\[
 c_*\left(\max(D_i,d_0)+\sum_{j=1}^N(d_j-d_{j-1})P_j\right)+R_*<D_i.
\]
This proves \eqref{eq:D} by induction, since for any fixed $y\ge Y_*$ a maximum exceeding $D_i$ within the block would contradict the strict inequality. Indeed, replacing $D_i$ by this maximum on both sides increases the right side by at most $c_*$ times the increase on the left, and $c_*<1$. At the left endpoint the same estimate applies directly, since $2(t-v)>T$ except at a single endpoint of integration. The construction also checks
\begin{equation}\label{eq:seedhigh}
 D_i\le 1.02\,10^{-7} e^{2(6.5-T-\Delta)}\qquad(T\ge5).
\end{equation}

\section{The positive half-line beyond the finite checks}\label{sec:right}
Here $t\ge6.5$, $m=m(t)>204$. Put $q=\sqrt m\,y$,
\[
 H_0(q)=
 \begin{cases}
 e^{-.30q^2}&0\le q\le6,\\
 e^{-10.8}(6/q)^4&q\ge6 .
 \end{cases}
\]
We first prove, for $0\le y\le1.875$,
\begin{equation}\label{eq:bootstrap}
 |C(t,y)|\le H_0(q),\qquad
 |\partial_t C(t,y)|\le1.2my H_0(q).
\end{equation}
The same bounds for $5.5\le t\le6.5$ are finite checks in \file{cert.py}, as are
\begin{equation}\label{eq:mus}
 m(t)-2t-4<\mu(t)<m(t)-2t+1\quad(3\le t\le6.5),\qquad
 \mu(t)>.84m(t)\quad(5.5\le t\le6.5).
\end{equation}

\subsection{Estimates for the real split}
The lower bound $\mu(t)>m-2t-4$ holds for all $t\ge6.5$. Otherwise use convexity $K(t-v)-K(t)\ge-v\mu(t)$ and
$(t-v)\log(1-v/t)\ge-v$ in the normalization of $W_t$. With $r=mv$ and $K(v)\ge0$ this gives
\[
 1\ge\int_0^{mt/2}e^{-r}\left[1+\frac r m(2-2\log 2+2\log r)\right]\dd r>1 .
\]
For the last inequality the full integral equals $1+(4-2\log2-2\gamma)/m$, with $\gamma$ Euler's constant, and the omitted integral is less than $1/m$ by $\log r\le r$ and $mt/2=e^t$.

Below write $W=W_t$ and $J(v)=F'(v)/F(v)=2+2\log v+\mu(v)$. We use
\begin{align}
 W(v)&\le e^{-.86mv} &&(0\le v\le .1),\notag\\
 W(v)&\le e^{-.52mv} &&(0\le v\le1),\qquad
 W(v)\le e^{-.52m}\quad(1\le v\le a).\label{eq:W}
\end{align}
Indeed $K(v)\le .41v$ up to one (Section~\ref{sec:finite}). On $[t-1,t]$, $\mu(s)\ge.84m(s)$, and on $[t-.1,t]$, $\mu(s)\ge .91m(s)$ by the lower bounds above. Integrate using $m(t-v)\ge me^{-v}$, then use monotonicity. On $(0,.1]$, $-2|\log v|\le J(v)<0$ by $\mu(v)\le K(.25)/(.25-v)$. On $[.1,1]$, $|J|\le6$ by $\mu(1)\le K(2)<1.7$.

Differentiating \eqref{eq:conv} at real $t$ and integrating once by parts gives
\[
 L_t:=\mu(t)+1+1/t+2\log t
   =m\left(1+\int_0^a J(v)W(v)\dd v-\tfrac12W(a)\right).
\]
Consequently
\begin{equation}\label{eq:Lt}
 .94m<L_t<1.01m,\qquad \mu(t)<2m.
\end{equation}
For clarity, prove the last inequality by first contact using \eqref{eq:mus}. Then $|J(v)|\le4m$ on $[1,a]$ by monotonicity of $\mu$ and $2+2\log t<m$. The positive contribution to the integral is at most
$6e^{-.052m}/(.52m)+4mt e^{-.52m}<.01$, which excludes contact and gives the stated upper bound. The lower bound follows from $\mu(t)>m-2t-4$ since $(2t+3-2\log t-1/t)/m<.06$.

\subsection{A small error in the differential equation}
Define $\rho=e^{\ii y}t/z$ and $D=\partial_t C$. Under \eqref{eq:bootstrap} up to the point in question we claim
\begin{equation}\label{eq:mainode}
 D=L_t(\rho-1)C+\mathcal E,\qquad
 |\mathcal E|\le .13myH_0(q).
\end{equation}
We give the details since the cancellation at $y=0$ is important. With the split point $a$ held fixed during differentiation, the derivative of the convolution in \eqref{eq:conv} is
\[
 2F(z)+2\int_0^a F'(v)F(z-v)\dd v-F(a)F(z-a)
           +\int_a^{z-a}F(v)F'(z-v)\dd v .
\]
This follows by the product rule and integration by parts on the two equal horizontal pieces. The logarithmic singularity of $F'$ at zero is integrable. Put $P_z(v)=Q_z(v)/Q_t(v)$. For $0\le v\le a$,
\[
 |P_z(v)|\le1,\qquad |P_z(v)-1|\le2yv/(t-v)
\]
by integrating the logarithmic derivative in $y$. After subtraction of the real equation multiplied by $\rho C$, the error consists of the following three terms.
\begin{enumerate}
\item $[-1/z+1/t-2\log(z/t)]C$, of modulus at most $.34y H_0(q)$.
\item The integral
\[
 m\rho\int_0^a J(v)W(v)\{P_z(v) C(t-v,y)-C(t,y)\}\dd v .
\]
\item The endpoint term $-m\rho W(a)\{P_z(a)C(a,y)-C(t,y)\}/2$ and the vertical integral in the differentiated formula multiplied by $e^z/(z z^{2z}\psi(t))$.
\end{enumerate}
For $v\le1$ the ratio of the envelopes at $t-v$ and $t$ is at most $e^{11v}$, since $0<(\log m)'<1$ and $|d\log H_0/d\log q|\le21.6$. The braces in the integral are bounded by
\[
 vyH_0(q)e^{11v}\left(1.2m+\frac{2}{t-1}\right)
\]
using the derivative estimate along the horizontal segment. Moreover
\[
 m\int_0^1 v|J(v)| W(v)e^{11v}\dd v < .074 .
\]
On $(0,.1)$ use $2(-\log v)e^{-.8mv}$ in place of $|J|We^{11v}$. Extending the signed integral to infinity gives $2(\log(.8m)-1+\gamma)/(.8^2m)$ after multiplication by $m$. The correction from $v>1$ is less than $10^{-6}$ by $\log v\le v$. On $[.1,1]$ integrate $6mv e^{-(.52m-11)v}$ out to infinity, giving less than $.00012$.

For $0\le s\le t$ the tilted first absolute moment is at most $\mu(t)+2\E |Z|\le3m$ by bounding the negative part under the tilt ($\E Z^2=7-2\pi^2/3$). Thus the braces for $v\ge1$ and at the endpoint are bounded by $7my$. On the vertical segment $|F'(a+\ii r)|\le5m |(a+\ii r)^{2(a+\ii r)}|\psi(a)$ for $0\le r\le1.875$. Use the same complex-power bound as in \eqref{eq:horizontal}, noting that $4^{-t}\psi(a)^2/\psi(t)=W(a)$. All terms from $v\ge1$, the endpoint and the vertical integral together have modulus at most $50t m^3 y e^{-.52m}$. Since $H_0(q)\ge .002/m^2$ here, this costs less than $.001myH_0(q)$. Combining the estimates gives \eqref{eq:mainode}, using
\[
 .34/m+.074(1.2+2/(m(t-1)))+.001<.13 .
\]

\subsection{Closing the estimates}
If $P$ is exponential with mean one then $\rho=\E e^{\ii y(1-P/t)}$. In particular $|\rho-1|\le y$ and $0\le1-\re\rho\le y^2/2$, since $\E(1-P/t)^2\le1$. Also
\[
 L_t\Im\rho\ge
 \begin{cases}
 .76my & (q\le6),\\
 .45my & (0\le y\le1.875).
 \end{cases}
\]
Indeed the argument is between $(1-1/t)y$ and $y$, and the modulus is $(1+y^2/t^2)^{-1/2}$. In the first range $y<.421$. In the second use concavity of sine on $[0,1.875]$ at the two possible endpoint arguments.

By \eqref{eq:mainode} we have $|D|\le1.14my H_0(q)$. For $G=e^{-\ii y\mu(t)}C$ we have $\partial_yG=\ii e^{-\ii y\mu(t)}D$. At a contact $|G|=H_0(q)$ the derivative of the modulus is at most $-(.76-.13)myH_0(q)$ up to $q=6$ and at most $-(.45-.13)myH_0(q)$ thereafter. These are strictly below the corresponding envelope derivatives, which are $-.6myH_0$ and $-4myH_0/q^2$. Use the left derivative at the join. Thus a first contact in $t$ is impossible, since at that $t$ the modulus cannot touch from below in $y>0$. To include $y=0$ use the continuous ratios $D/(my)$ and $(1-|C|)/(my^2)$ there. Letting $y\downarrow0$ in the differential equation yields $K''(t)/m\ge .76-.13>.6$ and $K''(t)/m\le1.14$. These strict margins and the seed tests justify continuation on every compact $t$-interval. This proves \eqref{eq:bootstrap}.

\subsection{The remaining frequencies}
For $y\ge1.875$ and $t\ge6.5$ we have
\begin{equation}\label{eq:highpos}
 |C(t,y)|\le E(t)h(y),\qquad E(t)=1.1\cdot10^{-7}\exp(2(6.5-t)).
\end{equation}
The starting estimate, also for $5\le t\le6.5$, follows from \eqref{eq:D} and \eqref{eq:seedhigh}. The envelope in \eqref{eq:bootstrap} is smaller than $h$ on its range for $t\ge6.5$ (compare first with the Gaussian for $q\le6$ and then with $h(1.875)$). Induct on doubling intervals in $t$, so the vertical term in \eqref{eq:horizontal} uses the already proved global bound $h$ at $t/2$. For each fixed $y$ at first contact, divide \eqref{eq:horizontal} by $E(t)h(y)$. Its right side is at most
\[
 \frac{t}{|z|}\left(1+\int_0^1 m W(v)(e^{2v}-1)\dd v
                  +\frac{mt e^{-.52m}}{E(t)}\right)
       +\frac{3e^{-\alpha t+2K(a)-K(t)}}{E(t)} .
\]
For $v\le1$ use $E(t-v)/E(t)=e^{2v}$, and for $v>1$ use $h$. The integral is below $3/m$ by \eqref{eq:W}: integrate $2mv e^{-(.86m-2)v}$ on the positive half-axis and add the integral of $2mv e^{-(.52m-2)v}$ from $.1$ to infinity. For the last term use $e^{-\alpha t+2K(a)-K(t)}=e^t W(a)$. Both terms with $1/E(t)$ together are below $.01/m$ by \eqref{eq:W} (use $t\le m$ and $e^t=tm/2$). Since $|z|/t\ge1+1.7/t^2$ at $y=1.875$ and increases thereafter, and $m/t^2$ increases from a value above $4.8$, this contradicts contact.

\subsection{Positivity after inversion}
For fixed $t$ view $G$ as a function of $q$. Let $G_*$ solve the homogeneous equation
\[
 \frac{dG_*}{dq}=\frac{\ii L_t}{\sqrt m}(\rho-1)G_*,\qquad G_*(0)=1 .
\]
For $q\le6$ we have $e^{-.505q^2}\le |G_*|\le e^{-.38q^2}$ and a continuous argument bounded in absolute value by $1.01q^3/(6\sqrt m)$. By variation of constants,
\[
 |G-G_*|\le .13\int_0^q e^{-.38(q^2-u^2)} u e^{-.30u^2}\dd u
 =\frac{.13}{.16}(e^{-.30q^2}-e^{-.38q^2}).
\]
Hence the integral of $q^2\re G$ up to 6 exceeds $1.23-.032-.655$. Here the first number bounds the integral of $q^2e^{-.505q^2}$ from below, and the two losses bound the argument cost via $1-\cos w\le w^2/2$ and the displayed error, extended to infinity. The power part of $H_0$ costs at most $216e^{-10.8}<.005$. Finally \eqref{eq:highpos} costs at most $17m^{3/2}E(t)<.006$ since $\int_0^\infty y^2h(y)\dd y<17$ by the beta integral. Thus $m^{3/2}I(t,\mu(t))>0$.

\section{Finite verification}\label{sec:finite}
We give the computational details, including the truncation arguments. Files with suffix \file{.cpp} use the real and complex ball arithmetic of Arb and FLINT \cite{arb,flint}. The Python programs use the same type of outward enclosures via python-flint \cite{pyflint}. No external table of moments or density values is needed. The short script \file{constants.py} checks numerical margins in the two analytic tails, including the Gaussian integrals.

\subsection{Real bounds for the analytic continuation}
For the proof of Theorem~\ref{th:shape} we need only
\[
\begin{array}{c|rrrrrr}
 r&1&2&4&4.8&5.5&7.5\\ \hline
 K(r)<&.41&1.7&16.5&38.5&78&516
\end{array}
\qquad
 K(-r)\le .56r\log r-.22r\quad(r\ge16).
\]
For $|t|\le1/4$ use $K(t)\le t^2$. Indeed, at first contact on either side the fixed point gives $1\le \E e^X$ with $X=tg(U)-2t^2U(1-U)$. But $\E X=-t^2/3$, $\E g^2=(7-2\pi^2/3)/3$ by integration, $\|X\|_2\le |t|(\sqrt{\E g^2}+1/8)$ and $X\le1/4$. The second order remainder gives $\E e^X<1$. The variance at zero is $3\E g^2$ by the recursion, which starts the comparison.

For either sign $\sigma$, on a mesh of width $h=1/60$, suppose $a_j$ bounds $K(\sigma jh)$, $j<i$. To test $a_i$, use the values at the mesh points $v=jh$, $t=ih$, of
\[
 a_j+a_{i-j}-a_i+\sigma[t+2(v\log v+(t-v)\log(t-v)-t\log t)] .
\]
For positive sign the chords majorize the normalized log integrand at a hypothetical contact. For negative sign add $h$ on the first and last subintervals, and $(h/4)(1/j+1/(i-1-j))$ on interior subinterval $j$. These are the chord errors for the entropy terms, by the second-derivative bound and $\max_{[0,h]}v\log(h/v)=h/e$. On an end cell the two contributions sum to at most $2h/e+h/[4(i-1)]<h$ since $i\ge16$. Integrate the exponentials of the chords exactly, dividing by $t$. An upper result below one proves the bound since increasing the hypothetical $K(\sigma t)$ only decreases the normalized chord integrals. This is \file{rup.py}. For the negative sign up to 16 the tests give excess over $.56r\log r-.22r$ below $.99$ everywhere, and below zero on $[8,16]$.

At a first contact beyond 16 at most one child needs the $.99$ allowance. With $\mathcal H(u)=-u\log u-(1-u)\log(1-u)$, the normalized integral is bounded above by
\[
 e^{.99}\int_0^1\exp\{r(1.44\mathcal H(u)-1)\}\dd u
 \le e^{.99}\sqrt{\pi/(2.88r)}<1,
\]
using $\mathcal H(u)\le\log2-2(u-1/2)^2$. This proves the asserted bounds.

\subsection{Moments and disks}
Put $P_j(z)=\prod_{l=1}^j(l+2z)$, $P_0=1$, and
\[
 B_*(z)=e^{2\gamma z}\Gamma(1+2z)\psi(z),\qquad a_j=[z^j]P_j(z)B_*(z).
\]
We recall the diagonal recursion of \cite[Section~5.1, Lemma~6]{roots}, with its derivation to specify the normalization
\[
 [z^n] e^{-z}P_{n+1}(z)B_*(z)=\sum_{j=0}^n a_j a_{n-j}.
\]
To verify it, write $v=uz$, $w=(1-u)z$. The equation for $e^{-z}B_*(z)$ has integrand $B_*(v)B_*(w)$ times
\[
 \frac{\Gamma(1+2v+2w)}{\Gamma(1+2v)\Gamma(1+2w)}u^{2v}(1-u)^{2w}.
\]
Multiply by $P_{n+1}(v+w)$. To extract degree $n$, take each bivariate coefficient of degrees $j,n-j$ after integrating with extra weight $u^j(1-u)^{n-j}$. The beta integral cancels $P_{n+1}$, leaving $P_j(v)P_{n-j}(w)$. Coefficients can be taken under the integral on small disks by integrable domination. The unknown coefficient of $B_*$ has net multiplier $(n-1)n!$ for $n\ge2$, and the initial coefficients are $1,0$.

The program \file{moments.cpp} calculates these coefficients through $N=3600$. The files \file{gamma.cpp} and \file{make.cpp} recover $\psi$ by multiplying by the formal exponential of $\sum_{j=2}^N -(-2)^j\zeta(j)z^j/j$. All power series operations here are finite modulo $z^{N+1}$.

For each row of the table put $A_*=2RL/(R+L)$, $p=(L-R)/(L+R)$, and use $z=A_*w/(1+pw)$. The image of the unit disk has real diameter $[-L,R]$. The real bounds above imply $|e^{dz}\psi(z)|\le e^M$ throughout by log-convexity on the real axis and the triangle inequality.
\[
\begin{array}{rrrr}
 R&L&d&M\\ \hline
 4&240&2.8&28\\
 4.8&65&2.35&50\\
 5.5&20&2&89\\
 7.5&7.5&0&516
\end{array}
\]
In \file{disks.cpp} if $c_j=[z^j]e^{dz}\psi(z)$ then the coefficient of $w^n$ for $n>0$ is
$\sum_{j=1}^n c_j A_*^j\binom{n-1}{j-1}(-p)^{n-j}$.
For the last row only rescaling is needed. The evaluation in \file{grid.cpp} adds the Cauchy remainder $e^M |w|^{N+1}/(1-|w|)$ before removing the exponential factor. Only evaluations with $|w|<1$ are used. Surplus nodes outside a disk are discarded. The code checks that each required interpolation range is covered.

\subsection{Analytic interpolation on rectangles}
The real tilt intervals and their widths $h$ in \file{grid.cpp} are
\[
\begin{array}{c|rrrrrr}
\text{endpoints}&[-64,-32]&[-32,-16]&[-16,-4]&[-4,0]&[0,1]&[1,2.5]\\ \hline
h&2&1&1/2&1/4&1/4&1/8\\[2pt]
\text{endpoints}&[2.5,3.5]&[3.5,4.5]&[4.5,5]&[5,5.5]&[5.5,6.5]\\ \hline
h&1/16&1/16&1/32&1/32&1/64
\end{array}
\]
For each of the 216 centers $t_0$ choose any real dyadic $m_0$ near the mean for conditioning. Its accuracy is immaterial. For each frequency center $jh$ interpolate
\[
 U_j(w)=e^{-m_0h(w+\ii j)}\psi(t_0+h(w+\ii j))/\psi(t_0)
\]
at $w=\ii l/8$, $-8\le l\le8$. On $|w|=5$ a bound $A_0$ is the sum of the two values $U_0(\pm5)$ by convexity. We check $A_0<10$. The degree-16 interpolant in \file{common.py} has error on $|w|\le r<5$ at most
\[
 e(r)=\frac{A_0r}{5-r}\prod_{l=1}^8\frac{r^2+(l/8)^2}{25-(l/8)^2}.
\]
Indeed apply the residue formula for interpolation error on that circle with nodal polynomial $w\prod_{l=1}^8(w^2+(l/8)^2)$. The rectangles $|\re w|,|\Im w|\le1/2$ have radius less than $.711$. We use the error at $.711$ and for derivatives of order $k$ the Cauchy bound $k!e(.9)/.18^k$ (at real endpoints one can use $.39$ instead of $.18$). The few radii entered as binary floating-point numbers still have slack in these strict radius inequalities. All centers and subdivision endpoints used to index the mesh are dyadic. The slightly enlarged cutoff $.8401$ in \file{cert.py} covers $.84$ with room for rounding.

For details of the tests let $t=t_0+hd$, $y=h(j+l)$ and $w=d+\ii l$. Then $e^{-\ii m_0y}C(t,y)=U_j(w)/U_0(d)$, and
\[
 \mu(t)=m_0+\frac{U_0'(d)}{hU_0(d)},\qquad
 K''(t)=h^{-2}(\log U_0)''(d).
\]
The code uses these identities, differentiating the ratio at fixed $y$ for the bound on $D$. To enclose the centered argument sharply, start with its value at the center of a subrectangle and use the mean value theorem in both coordinates. The two partial derivatives with respect to $d,y$ are
\[
 \Im(U_j'/U_j)(w)-hyK''(t),\qquad
 h^{-1}\re(U_j'/U_j)(w)-(\mu(t)-m_0).
\]
The denominator must exclude zero for the argument test to succeed. One can use any continuous lift from the center.

In the cell at frequency zero the code bounds the real part of the second logarithmic derivative in physical units. A lower bound $10/c$ gives modulus at most $e^{-5y^2/c}\le(1+y^2/c)^{-5}$. For \eqref{eq:leaf} it uses the range $[.462/s,.564/s]$ and bounds the absolute real part of the third logarithmic derivative by $.60/s^2$. Integrating from zero gives both the modulus bounds and the cubic argument bound. For \eqref{eq:bootstrap} it uses real part greater than $.6m$ and absolute value less than $1.2m$ for the second logarithmic derivative, integrating once for the bound on $D/C$ and twice for the modulus. All these inequalities are for the whole cell, with subdivision when needed. The complex logarithmic derivatives are evaluated as rational expressions wherever the denominator excludes zero. The real-axis checks use the same interpolation with $y=0$.

\subsection{Inversion on the middle interval}
In \file{central.py} use the single tilt $t_0$ throughout the interval
\[
 [\mu(t_0-h/2),\mu(t_0+h/2)] .
\]
The interval is enclosed using the endpoint derivatives. For positive $t_0$ integrate to $Y(t_0+h/2)$, and for negative $t_0$ to $54,44,32,24$ respectively in the first four ranges of the mesh table. The negative-tilt high-frequency estimate used here holds at every frequency for $-t_0\le64$. On the positive side use \eqref{eq:D}. The omitted integral is bounded by integrating $y^2(1+y^2/c)^{-5}$ times the applicable multiplier. With $w=y/\sqrt c$ the primitive reduces to the difference of the order-four and order-five integrals of $(1+w^2)^{-k}$, obtained by integration by parts.

More explicitly set $X=x-m_0$ and $w=\ii(y/h-j)$. Multiply the interpolant by
\[
 e^{-\ii Xhj}\left(\sum_{k=0}^9\frac{(-Xhw)^k}{k!}\right)
             (jh-\ii hw)^2 .
\]
Integrate the polynomial by its antiderivative with $\dd y=-\ii h\dd w$, taking real parts. The absolute error is bounded by the cell length times the largest $y^2$ there times
$e(.711)+2(|X|h/2)^{10}/10!$, since the true normalized function has modulus at most one on this line and the phase has imaginary exponent. When necessary subdivide the $x$-interval into eight equal parts. The program verifies that every resulting lower bound exceeds the omitted integral bound. The smallest displayed difference in the run was $0.00054255$ rounded down to eight decimal places. Only the interval comparisons enter the proof.

The 216 ranges meet at their exact mean endpoints and cover $[\mu(-64),\mu(6.5)]$. Combining the inversion tests with the two half-line arguments proves strict negative curvature everywhere.

\paragraph{Locating the mode.}
The final test for Theorem~\ref{th:shape}, \file{mode.py}, uses $t_0=-1/8$ and cutoff 24. Replace $(jh-\ii hw)^2$ in the preceding integration by $-t_0-\ii jh-hw$ and bound the corresponding factor in the cell error by $|t_0|$ plus the maximum frequency. This encloses $\pi e^{t_0 x-K(t_0)} f'(x)$, since differentiation of the inversion kernel for $f$ multiplies it by $-t_0-\ii y$. With $c=42-19t_0$, the omitted part costs at most
\[
 (1+|t_0|/24)\int_{24}^\infty y(1+y^2/c)^{-5}\dd y
 =(1+|t_0|/24)\frac c8(1+576/c)^{-4}.
\]
The lower bound at $-.2717$ exceeds $.00030$ and the upper bound at $-.2716$ is below $-.00010$. This brackets the unique mode and completes the proof. \hfill$\square$

\section{The first excess zeros}\label{sec:orders}
\begin{theorem}\label{th:zeros}
For $1\le k\le8$ every real zero of $f^{(k)}$ is simple. In increasing order of $k$, the numbers of zeros are
\[
 1,\quad 2,\quad 3,\quad 4,\quad 5,\quad 6,\quad 7,\quad 10.
\]
In particular order eight is the first failure of the bell-shape condition. For every $k\ge8$ there are at least $k+2$ sign changes. The mode $x_*$ and its height satisfy
\begin{align*}
 -.27163555740051390186430735086 &<x_*<-.27163555740051390186430735085,\\
  .67923686313032849360165976733 &<f(x_*)<.67923686313032849360165976734 .
\end{align*}
\end{theorem}
The propagation of excess sign changes follows by taking successive differences of values of alternating sign, adding points near either infinity with values close to zero, and applying the mean value theorem. All derivatives vanish at infinity \cite{fj}. This sharpens the order-eleven witness in \cite{roots}. The proof of the exact counts has three parts.

\subsection{Derivative signs to the left}
For $s\ge64$ and $1\le k\le8$ take $x=\mu(-s)-k/s$. These choices cover $x\le-2.5$ by continuity, since $\mu(-64)-8/64>-2.5$ by the first mean enclosure. Put $b=q/\sqrt{s}$ and $y=sb$. In the centered inversion of Section~\ref{sec:left}, the additional multiplier for
$\pi e^{-sx-K(-s)}f^{(k)}(x)/(s^k\sqrt s)$ is
$e^{\ii kb}(1-\ii b)^k$. Its modulus lies between one and $R(q)=(1+q^2/64)^4$ and its argument, taken continuously, is between zero and $8q^3/(3\cdot512)$.

On $0\le q\le .84\sqrt s$ the main integral is therefore at least
$\int_0^{6.72} e^{-.282q^2}\dd q>1.6$. The two losses from the argument and the small leaves are bounded as in Section~\ref{sec:left} by
\begin{align*}
 &\tfrac12\int_0^\infty R(q)e^{-.231 q^2}
 \left(\sqrt{.062}\,q+(.1/8+8/(3\cdot512))q^3\right)^2\dd q<.53,\\
 &2\int_0^\infty R(q)(e^{-.230995q^2}-e^{-.231q^2})\dd q<.001 .
\end{align*}
For $d=19+42/64$ and $z=6.72$ the remaining absolute integral is bounded by
\[
 \int_z^\infty R(q)(1+q^2/d)^{-5}\dd q
 \le \left(\frac{1+z^2/64}{1+z^2/d}\right)^4\frac d z<.22 .
\]
The Gaussian moment recurrence and these inequalities are checked by \file{leftsigns.py}. At $s=64$ the unsplit leaf suffices. Thus all eight derivatives are positive throughout the stated half-line.

\subsection{Derivative signs to the right}
For $1\le k\le7$ and $x\ge8$, and also for $k=8$ and $x\ge9$, we have
$(-1)^k f^{(k)}(x)>0$. The following argument uses \file{positive.py}.
For $t>0$ define
\[
 J_k(t,x)=\int_0^\infty\re\big\{
 e^{-\ii xy}C(t,y)(1+\ii y/t)^k\big\}\dd y
 =\frac{\pi(-1)^k}{t^k}e^{tx-K(t)} f^{(k)}(x).
\]
The identity follows by differentiating the inversion formula, justified through order eight by the $O_t(y^{-10})$ bound.

For $t\ge6.5$ and $x=\mu(t)$ substitute $q=y\sqrt m$ as before. On $0\le q\le6$ the integral of $\re G$ exceeds $1.24-.005-.15$. This uses the estimates of Section~\ref{sec:right} with the $q^2$ weight removed. In detail, $\int_0^6 e^{-.505q^2}\dd q>1.24$ and the two loss bounds are
\[
 \frac{1.01^2}{72\cdot204}\int_0^\infty q^6e^{-.38q^2}\dd q<.005,\qquad
 \frac{.13}{.16}\int_0^\infty(e^{-.30q^2}-e^{-.38q^2})\dd q<.15.
\]
The remaining unweighted loss up to $y=1.875$ is at most $\int_6^\infty H_0(q)\dd q=2e^{-10.8}$. On the full interval $0\le y\le1.875$, inserting the polynomial changes the integral in $q$ by at most
\[
 \frac{8(1+(1.875/6.5)^2)^{7/2}}{6.5\sqrt{204}}
 \int_0^\infty qH_0(q)\dd q<.20
\]
by integrating its derivative. Above $y=1.875$ the absolute contribution to $\sqrt m J_k$ is at most $\sqrt m E(t)\pi\sqrt{42}/2<.000017$ by \eqref{eq:highpos} and $t^2\ge42$. This proves positivity for $x\ge\mu(6.5)$.

For the finite part, number the tilt intervals from zero. Use intervals 111 through 215 with their respective mean ranges, extending the lower endpoint of the first range to 9. For $[8,9]$ use interval 106 and orders through seven. In the inversion computation replace the quadratic multiplier by $(1+\ii jh/t_0+hw/t_0)^k$ and use degree 15 for the phase polynomial. At a cell with upper frequency $y_+$ the error bound is the cell length times
\[
 (1+y_+^2/t_0^2)^{k/2}
 \big[e(.711)+2(|X|h/2)^{16}/16!\big].
\]
For the tail use \eqref{eq:D}. For even $k$ expand
$(1+y^2/t_0^2)^{k/2}=[1-B+B(1+y^2/42)]^{k/2}$ with $B=42/t_0^2$ and use the same elementary integral recurrence. For odd $k$ take the geometric mean of the adjacent even bounds by Cauchy--Schwarz. The program bisects the $x$-intervals as needed and verifies every lower bound for $J_k$ exceeds $.0001$.

\subsection{Uniform approximation on the frequency axis}
For the compact interval of $x$ we use a second inversion, independent of the tilted rectangle integration. Let
\[
 U(y)=e^{2\ii y\log y}\psi(\ii y),\quad U(0)=1,\qquad
 y e^{-\ii y}U(y)=(U*U)(y),\qquad |U(y)|\le h(y).
\]
This is the convolution identity of Zacharovas \cite[Section~2, second display, p.~2]{Zacharovas}, obtained by changing variables in the fixed point. Keep $U$ exact on $[0,1]$. On $n\le y\le n+1$, $1\le n<120$, \file{panels.py} constructs a polynomial $P_n(y-n)$ of degree below $N=80$. Write $P$ for the resulting piecewise approximation. At common endpoints either adjacent bound applies to its own polynomial.

Use nodes $x_i=(1+\cos((2i+1)\pi/(2N)))/2$, $0\le i<N$. For exact data the interpolation error is at most
\[
 \frac{2R}{R-1/2}\frac{\exp(M+2R(1+\log d))}{\rho^N-\rho^{-N}},
 \qquad \rho=2R+\sqrt{4R^2-1}.
\]
Indeed use the Cauchy interpolation remainder on the circle about $n+1/2$ of radius $R$. On it $|T_N(2z-2n-1)|\ge(\rho^N-\rho^{-N})/2$ by the Joukowski formula for the Chebyshev polynomial. Here $|z|\le d$, $\re z>0$, $|\psi(\ii z)|\le e^M$, and $|\re z\,\arg z|\le|\Im z|$. If $|z|<1$ use $|\Im z\log|z||\le1/e$. For $n=1,2,\ge3$ use respectively
$(R,d,M)=(1.48,3,2),(2.45,5,6),(3,123,6)$ by Section~\ref{sec:finite}, including $K(3)<6$ from \file{rup.py}. The resulting error bounds $e_n$ are $10^{-51},10^{-65},10^{-62}$.

Errors in nodal values are amplified by at most 6. In angle coordinates the cardinal functions are
$[D_{N-1}(\theta-\theta_i)+D_{N-1}(\theta+\theta_i)]/(2N)$
by cosine orthogonality, with $D_{N-1}$ the Dirichlet kernel. The reflected nodes are a uniform circle grid. On either side of $\theta$ the distances in a half circle are at least $j\pi/N$, $0\le j<N$ (use half-open arcs). Use $|D_{N-1}|\le2N$ at the first point and $1/\sin(r/2)\le2/r+.4$ at distance $0<r\le\pi$ elsewhere. The latter follows from monotonicity of $1/\sin v-1/v$ on $(0,\pi/2]$, since $\sin^2v\ge v^2\cos v$ by the Taylor bounds of degrees three and four. The sum is at most $2+(2/\pi)\sum_{j=1}^{79}1/j+.4<6$.

For $n\le13$ bound the maximum nodal discrepancy $\epsilon_n$ directly with the first disk of Section~\ref{sec:finite}. For $n\ge14$ use as $\epsilon_n$ an upper bound on the maximum absolute residual of
$y e^{-\ii y}P(y)-(P*P)(y)$ at the nodes, divided by $n$. The linear solve merely proposes coefficients. The residual is evaluated anew with ball arithmetic. For $y=n+x$ the terms with cell indices summing to $n$ integrate on $[0,x]$ using
\[
 \int_0^x v^i(x-v)^j\dd v=\frac{i!j!}{(i+j+1)!}x^{i+j+1}.
\]
For indices summing to $n-1$ reflect both polynomials about $1/2$ and replace $x$ by $1-x$. Terms with one index zero use the integrals of $U(v)(x-v)^j$ on $[0,x]$ and $U(v)(1+x-v)^j$ on $[x,1]$.

For these terms expand $\psi(\ii v)$ through degree 259 with error at most $(4/3)e^{17}4^{-260}<10^{-140}$ by the radius-four disk. In the moments of the other factor, truncate $\exp(2\ii v\log v)$ before term 120 with error at most $(2/e)^{120}/120!<10^{-180}$ by the imaginary exponential remainder. Integration by parts gives
\[
 \int_0^z v^{r+l}\frac{\log^l v}{l!}\dd v
 =\frac{z^D}{D}S_l(D),\quad D=r+l+1,\quad
 S_0(D)=1,\quad S_l(D)=\frac{\log^l z}{l!}-\frac{S_{l-1}(D)}D.
\]
The program includes the first truncation error after summing the moments with the Taylor coefficients, and the second in each individual moment.

Put $E_0=0$, $b_j=h(j)$, and $E_n=e_n+6\epsilon_n$ for $1\le n\le13$. Subsequently set
\[
 E_n=\frac{e_n+6\epsilon_n+
  (6/n)\sum_{j=0}^{n-1}(2b_j+E_j)
  \max(E_{n-1-j},\mathbf1_{\{j>0\}}E_{n-j})}{1-12/n},
\]
where the second entry for $j=0$ is defined to be zero. These are uniform errors. Indeed use $(U+P)*(U-P)$ for the convolution difference. On the $j$th cell of the first factor the second argument belongs to one of the two indicated cells. For $j=0$ additionally allow the as yet unknown error on cell $n$, at a cost of $12/n$ times that error after interpolation. The final partial cell of the first factor has exact second factor difference zero. Absorbing proves the recurrence. All $E_n$ are below $10^{-41}$.

\subsection{Quadrature and counting}
On $[0,L]$, $L=120$, the program \file{roots.py} verifies $|U(y)|\le80e^{-.8y}$ by summing absolute coefficients of $P_n((1+z)/2)$ and adding $10^{-41}$ (on the first cell use one). For $T>L$ integrate $y^8|U*U|$ from $L$ to $T$ to bound $J_T=\int_L^T y^9|U(y)|\dd y$, in fact with equality before taking the convolution majorant. When both arguments are at most $L$ the cross section has length at most $L$, giving at most
$80^2 L^9e^{-.8L}/(.8-8/L)$ by the tangent bound for $\log y$. Otherwise designate one argument $u>L$ and use $(u+v)^8\le u^9(1+v/L)^8/L$. The resulting cost is at most
\[
 J_T\frac2L\int_0^\infty h(v)(1+v/L)^8\dd v
 \le J_T\frac2L(1+42/L^2)^4\frac{\pi\sqrt{42}}2<.18J_T .
\]
Thus $J_\infty<10^{-18}$ by monotone convergence.

Compute $\pi f^{(k)}(x)$, $0\le k\le9$, by the real part of the integral of
$(-\ii y)^k\psi(\ii y)e^{-\ii xy}$ on the positive half-axis. Use 64-point Gauss--Legendre quadrature in each unit interval, using positivity and exactness through degree 127 \cite{dlmf}. After multiplication by $L^{9-k}$ the sum of all absolute errors is below $10^{-16}$, using the following bounds.
\begin{itemize}
\item The tail costs at most $J_\infty$. For the true integrand on the circle of radius two about each midpoint the modulus is at most $122^k e^{20}$ for $|x|\le9$. Taylor truncation after degree 127, exactness and positivity of the quadrature give a total scaled error at most $4Le^{20}122^9/4^{128}$.
\item Recover $\psi(\ii y)$ at the nodes by removing the phase from $P$. On the first interval use its Taylor series through degree 149 with error at most $(4/3)e^{17}4^{-150}$. The total scaled substitution error is below $2L^{10}10^{-41}$.
\item On $j/8\le x\le(j+1)/8$, $-20\le j<72$, expand the spatial phase about the midpoint through degree 72. Since $|y\Delta x|\le7.5$, the scaled remainder costs at most $2L^{10}7.5^{73}/73!$.
\end{itemize}
For each order through eight, enclose the corresponding polynomial on each interval, padding by the stated error. A strict sign excludes roots. Otherwise a certified strict sign at the next order and strict endpoint signs determine whether there are zero or one simple roots. Bisect if neither test decides. Every branch terminates. For example the ten disjoint open intervals for order eight have endpoints, in units of $1/16$,
\[
 \begin{gathered}(-29,-28),\quad(-25,-24),\quad(-20,-18),\quad(-16,-14),\quad(-8,-6),\\
 (-2,0),\quad(6,8),\quad(10,12),\quad(18,20),\quad(46,48).\end{gathered}
\]
The same enclosures give opposite derivative signs at the two mode bounds. At their midpoint add an error of $17/(8\pi)$ times the square of their separation for the height, using $\|f''\|_\infty\le17/\pi$ and $f'(x_*)=0$. This proves the theorem. \hfill$\square$
\section{A nonconstant oscillation in the left tail}\label{sec:dual}
Write $\ell=\log2$, $a=2\ell-1$, $b=a/\ell$. Knessl and Szpankowski \cite[(59), (63), (86)]{ks} assume an expansion of $k(s)$ whose term of order $s$ after $bs\log s$ has a constant coefficient. Fill and Janson \cite[Remark~1.1(c)]{fj} singled out this assumption. It would give a constant limit for $\log[-\log h(x)]-x/b$, with $h$ either the left-tail probability \cite[(1.6)]{J} or the density \cite[(1.1)]{fhleft}. Theorem~2 and Corollary~11 of \cite{left} give the periodic scale, derivative ratios and one-sided bounds while leaving constancy undecided. The next result gives full equivalents and distinguishes the phases.

\begin{theorem}\label{th:osc}
There is a smooth positive function $I$ with $I'>0$, $I''>0$ and $I(x+a)=2I(x)$. Write $s=I'(x)$ and $v=s/I''(x)$. As $x\to\infty$,
\begin{align*}
 f(-x)&\sim \frac2\pi\sqrt{\frac{2-v}{v}}\,s e^{-I(x)},&
 \Pr(Z\le-x)&\sim f(-x)/s,\\
 f^{(j)}(-x)&\sim s^j f(-x) \quad (j\ge1\text{ fixed}),&
 -(\log f)''(-x)&\sim s/v .
\end{align*}
For both $h(x)=f(-x)$ and $h(x)=\Pr(Z\le-x)$,
\[
 \log[-\log h(x)]=x/b+P(x)+o(1),\qquad P(x)=\log I(x)-x/b .
\]
The least positive period of $P$ is $a$ and $\max P-\min P>9\cdot10^{-9}$.
\end{theorem}
Here and below $I$ is a rate function distinct from the two-argument integral in Section~\ref{sec:shape}. We first derive the equivalents analytically, then certify the oscillation using just the first disk. In particular this last computation does not require the root counts.

\subsection{The dual exponential family}
Use $A,B,k$ from Section~\ref{sec:left}. In this section let
\[
 W(u)=\int_0^\infty e^{ur-B(r)}\dd r,\qquad
 L(u)=\log W(u),\qquad m(u)=L'(u).
\]
All moments exist for every $u$ because $1.417/r\le B''(r)\le2/r$. The convolution identity $rA(r)=e^{-r}(A*A)(r)$ gives
\[
 W'(u)=W(u-1)^2,\qquad \log m(u)=2L(u-1)-L(u).
\]
This real delay equation is related to the imaginary shift in the Laplace transform of Zacharovas \cite[eq.~(1)]{Zacharovas}. Here the transform integrates the negative real axis of $\psi$, which permits a probability interpretation. Under the probability density $\exp(ur-B(r)-L(u))$ the mean is $m$ and variance $m'>0$. In particular $m(u)<2m(u-1)$ by differentiation.

Let $R$ be the solution of $B'(R)=u$. As $u\to\infty$, $R\to\infty$. Relative to its maximum at $R$ the density lies between $e^{-2D}$ and $e^{-1.417D}$, where $D=r\log(r/R)-r+R$, by integration of the curvature bounds. On $[R/2,2R]$, $D$ is comparable to $(r-R)^2/R$, and outside it grows at least linearly with distance from this interval starting at a positive multiple of $R$. Consequently the maximum is comparable to $R^{-1/2}$ and all fixed absolute moments about $R$ of order $j$ are $O_j(R^{j/2})$. Thus $m=R+O(\sqrt R)$ and $m'\asymp R$. For the variance lower bound a sufficiently short interval of length $\delta\sqrt R$ about the mean has probability at most $1/2$.

For $u$ in any compact interval the following series converges locally uniformly with two derivatives.
\[
 L_\infty(u)=\lim_{j\to\infty}2^{-j}L(u+j)
 =L(u)-\sum_{j=1}^\infty 2^{-j}\log m(u+j).
\]
Indeed $m(u+j)\le2^jm(u)$, $(\log m)'=O(1)$ and $(\log m)''=O(\sqrt m)$ by the third moment estimate. It follows that
\[
 M=L_\infty'=m+O(1),\qquad N=L_\infty''=m'+O(\sqrt m).
\]
The three functions $L_\infty,M,N$ double under translation by one. Both $M$ and $N$ are positive for large arguments and hence everywhere. Also $L_\infty>0$ since it is increasing and doubles. In particular $m(u)\asymp2^u$ at infinity. Substituting $m(u+j)=2^jM(u)+O(1)$ in the series gives
\begin{equation}\label{eq:dualaccuracy}
 L(u)=L_\infty(u)+\log(4M(u))+O(1/M(u)).
\end{equation}

In fact $L_\infty$ is smooth. Here are details to justify higher differentiations. Write $\kappa_n=L^{(n)}$ for $n\ge1$. For any integer $h\ge1$,
\[
 |\kappa_n|=O_{h,n}\big((1+u)^{A_{h,n}}m^{1+(n-1-h)_+/2}\big)
 \qquad(u\to\infty)
\]
for some finite exponents. At $h=1$ use the moment bounds and the cumulant formula for centered variables. Each term of $(\log m)^{(n)}$ is a constant times a product of $\kappa_{j+1}/m$ with positive indices $j$ summing to $n$. Thus its growth is at most a polynomial in $u$ times $m^{(n-h)_+/2}$. Iterate $\kappa_n(u)=2\kappa_n(u-1)-(\log m)^{(n)}(u)$ from a fixed unit interval. Summing a geometric progression, with one extra polynomial factor allowed for equal rates, proves the assertion at $h+1$. Taking $h\ge n$ gives polynomial growth for $(\log m)^{(n)}$, sufficient for termwise differentiation of the series at every order.

\subsection{Two local limits}
Set $s=M(u)$, $D_u=N(u)/s$ and let $Q_u$ be the density of $(r-s)/\sqrt s$ under the dual law. Along every sequence with $u\to\infty$ and $D_u\to d$, we have $0<d<\infty$ and $Q_u\to\phi_d$ locally uniformly, where $\phi_d$ is the centered normal density of variance $d$. Indeed $L''(u+z/\sqrt s)/s\to d$ uniformly for bounded real $z$ by continuity and periodicity of $2^{-u}N(u)$. Taylor's formula for $L$ and $m-s=O(1)$ give convergence of the moment generating functions to $e^{dz^2/2}$. To pass from weak convergence to densities, $Q_u$ is uniformly bounded by the mode estimate and its logarithmic derivative on every fixed compact interval is bounded by integrating $B''$ from $R=s+O(\sqrt s)$. Local equicontinuity gives the claim.

Define
\[
 B_\infty(s)=us-L_\infty(u),\qquad
 \Lambda(s)=2s\log s-B_\infty(s),\qquad
 x=\Lambda'(s)=2\log s+2-u .
\]
Since $M'=N>0$ and $M$ doubles, these definitions cover all $s>0$. Evaluating $Q_u$ at zero and using \eqref{eq:dualaccuracy} gives
\[
 e^{k(s)}\sim \frac{4\sqrt s}{\sqrt{2\pi D_u}} e^{\Lambda(s)} .
\]
For bounded real $z$ the exact log moment generating function of $\sqrt s(-Z-x)$ under tilt $-s$ is
\begin{align*}
 k(s+\sqrt s\,z)-k(s)-\sqrt s\,zx
 &=2\{(s+\sqrt s\,z)\log(1+z/\sqrt s)-\sqrt s\,z\}
   +\log\frac{Q_u(z)}{Q_u(0)}\\
 &\longrightarrow (2-1/d)z^2/2 .
\end{align*}
This avoids differentiating an asymptotic equivalent. Convergence of moments follows by exponential uniform integrability. From Section~\ref{sec:left}, $sV(s)\ge .522(1-.000003/.164)>.521$ for $s\ge64$ by averaging the conditional variances. Thus
\[
 v(s)=s\Lambda''(s)=2-1/D_u,\qquad .521\le v(s)\le.583 .
\]
Indeed every phase recurs under $s\mapsto2s$. Also $\Lambda(2s)=2\Lambda(s)+2as$, so $x(2s)=x(s)+a$ and $x$ ranges over $\R$. The Legendre transform $I(x)=sx-\Lambda(s)$ has $I'=s$, $I''=s/v(s)$ and $I(x+a)=2I(x)$. Its positivity follows from monotonicity and doubling.

To invert with all derivatives, for $q=|y|/\sqrt{1+s}$ one has $|C(-s,y)|\le C_j(1+q)^{-j}$ uniformly over $s\ge0$ for each integer $j\ge2$. For $j=2$ use the high-frequency bound in Section~\ref{sec:left} and, on the remaining range, the modulus estimate from \eqref{eq:bad}, namely $\exp(-.230995 y^2/s)$. In the recursion the larger child has normalized frequency at least $q/2$ and the other at least $q\min(U,1-U)$. Use the order $j$ bound for the larger and order two for the smaller. Centrality of the split gives
\[
 \E (1+q\min(U,1-U))^{-2}\le2\int_0^{1/2}(1+qr)^{-2}\dd r=(1+q/2)^{-1}
\]
under the tilted split law. This proves the induction.

It follows by Fourier inversion that the tilted density $g_s$ of $\sqrt s(-Z-x)$ and each fixed derivative converge uniformly to the corresponding Gaussian quantities with variance $v(s)$, in the sense that the differences tend to zero. This follows along each convergent phase subsequence, which suffices by compactness. In particular
\[
 f(-x)=e^{k(s)-sx}\sqrt s\,g_s(0),\qquad
 \frac{\Pr(Z\le-x)}{f(-x)}=\frac1s\int_0^\infty e^{-r}
                  \frac{g_s(r/\sqrt s)}{g_s(0)}\dd r .
\]
Substitution gives the two equivalents, using $D_u^{-1}=2-v(s)$. Differentiating the exact tilted density at fixed $s$ gives the derivative and log-curvature assertions. Since $s$ and $I$ both double on translating $x$ by $a$, the double-log formula follows.

\subsection{The dyadic phase is nonconstant}\label{sec:wave}
For $H(u)=2^{-u}L_\infty(u)$ the following strict enclosures hold.
\begin{align*}
 .34765103751 &< 2^{-1/4}L_\infty(1/4)<.34765103752,\\
 .34765103627 &< 2^{-3/4}L_\infty(3/4)<.34765103628 .
\end{align*}
We give the details of the certificate, implemented by \texttt{phase.py}.
It needs only the first disk expansion and the real-axis majorant from Section~\ref{sec:finite}.

\paragraph{The tail of the dyadic limit.}
Recall $W'(u)=W(u-1)^2$, hence
\[
 \log m(u)=2L(u-1)-L(u),\qquad
 0<m(u)<2m(u-1).
\]
The inequality follows by differentiation, since $m'(u)$ is a strictly positive variance.
At any $u$ with $1<m(u)<2^{49}$, telescoping and monotonicity give
\[
 0\le L(u)-L_\infty(u)
 =\sum_{j=1}^\infty 2^{-j}\log m(u+j)
 \le 51\log 2.
\]
Thus values of $L$ at $46+1/4$ and $46+3/4$ suffice. We enclose these by the method of steps for the delay equation.

\paragraph{Initializing on $-1\le u\le0$.}
Substitute $r=e^z$, so that $W(u)$ is the integral over the real line of
\[
 G_u(z)=\exp\{z+(u-2z)e^z\}\psi(-e^z).
\]
Write $z=x+\ii\theta$, $r=e^x$, $s=r\cos\theta$. On $|\theta|\le1/4$, use
$K(-s)\le .56s\log s-.22s+.99$ and $2\theta\sin\theta\le1/8$ to obtain
\[
 |G_u(z)|\le r\exp\{.99-1.44s\log r\}.
\]
This is at most $8r$ for $r\le3$, $re^{-r}$ for $r\ge3$, and $re^{-4r}$ for $r\ge33$. In particular either horizontal boundary has integral of the modulus below 30. For spacing $h=1/32$ the infinite trapezoidal rule has error at most $60/(e^{16\pi}-1)$. Indeed, periodize $G_u$ with period $h$ and multiply by $h$. Its zeroth Fourier coefficient is the desired integral. Moving the contours to the two boundaries bounds the other coefficients by $30e^{-16\pi |k|}$, and the absolute convergence justifies evaluation at zero. Keeping only nodes $jh$, $-1600\le j\le112$, costs at most $8e^{-50}+e^{-132}/4$, by integral comparison with the two extreme bounds.

Write $u=(x-1)/2$, $|x|\le1$. The resulting sum is a positive combination of $e^{rx/2}$. We compute its coefficients through degree 64, using the first disk with its Cauchy error for $\psi(-r)$. The code verifies that the full finite sum at $x=2$ is below 10, so the Taylor remainder is at most $10/2^{65}$. Denote the polynomial by $P$. The combined error is below $10^{-18}$.

For a polynomial $p$ write $\|p\|_1$ for the sum of the absolute coefficients and $d(p)=p(0)-\|p-p(0)\|_1$. We check $d(P)>1/4$. A polynomial $E_0$ approximates $L((x-1)/2)$ with uniform error at most
\[
 e_0=10^{-15}+|E_0(0)-\log P(0)|
        +\frac{\|E_0'P-P'\|_1}{d(P)}.
\]
This follows by integration from zero after bounding the error in the logarithm of the initial sum.

\paragraph{Validated continuation.}
For $1\le j\le47$ let $E_j(x)$ approximate $L(j-1/2+x/2)$ on $[-1,1]$.
The program proposes degree-28 polynomials by Newton collocation at the Chebyshev roots. Only the following checks on their dyadic coefficients are needed. Put $R=E_j$, $P=E_{j-1}$. Check $d(R')>0$ and bound the uniform residual $\log(2R')+R-2P$ by
\[
 \eta=|\log(2R'(0))+R(0)-2P(0)|
     +\frac{\|R''+(R'-2P')R'\|_1}{d(R')}.
\]
The new uniform error is at most
\[
 e_j=2e_{j-1}+\eta+|P(1)-R(-1)|.
\]
Indeed $R\pm e_j$ bracket the true value at the left endpoint. The derivative of $e^{R+e_j}$ is at least $\frac12\exp(2P+2e_{j-1})$, and that of $e^{R-e_j}$ is at most $\frac12\exp(2P-2e_{j-1})$. These bound the derivative of $W(j-1/2+x/2)$ above and below by the delay equation. Integration proves the error bound.

The final check gives $2^{-46}e_{47}<3\cdot10^{-15}$. At $x=\pm1/2$ the adjacent secant slopes over $u$-intervals of length $1/4$ enclose $m(u)$ strictly between $2$ and $2^{48}$ by convexity. Thus $1<m(u)<2^{49}$ throughout $[46,47]$ by monotonicity and $m(u+1)<2m(u)$. The dyadic tail bound and $L_\infty(u+1)=2L_\infty(u)$ now give the two disjoint intervals claimed above.
In fact the fundamental period is exactly one. For
$H(u)=2^{-u}L_\infty(u)$ and $\lambda=(\log2)/2+\pi\ii$,
the first Fourier coefficient $\int_0^1 H(u)e^{-2\pi\ii u}\,du$
differs from
\[
 -\frac{2^{-46.5}}2\int_{-1}^1 E_{47}(x)
       \sum_{k=0}^{50}\frac{(-\lambda x)^k}{k!}\,dx
\]
by at most $2^{-46}(e_{47}+51\log 2+2\|E_{47}\|_1 |\lambda|^{51}/51!)$.
Indeed use periodicity to integrate over $[46,47]$ and bound the exponential Taylor remainder on the real segment by $2|\lambda|^{51}/51!$. Polynomial integration in \texttt{phase.py} gives a modulus greater than $4\cdot 10^{-10}$ after this error. Translating the Fourier integral by any period $p$ now forces $e^{2\pi\ii p}=1$.

\subsection{Transfer of periods and amplitude}
If $P$ has period $p>0$, then $I(x+p)=\rho I(x)$ for $\rho=e^{p/b}$. Taking Legendre transforms gives
\[
 \Lambda(\rho s)=\rho\Lambda(s)+\rho ps,\qquad
 B_\infty(\rho s)=\rho B_\infty(s)+\rho(p/a)s,\qquad
 L_\infty(u+p/a)=\rho L_\infty(u).
\]
Thus $p/a$ is a period of $H(u)=2^{-u}L_\infty(u)$, proving minimality. To quantify the effect note that $I=2s-L_\infty(u)$, so $P'(x)=0$ exactly when $s=\ell L_\infty(u)$, equivalently $H'(u)=0$. At those points
\[
 P(x)=\log b-2/b-\log(\ell H(u))/a .
\]
The stationary points correspond bijectively. The two certified intervals now give
\[
 \max P-\min P=a^{-1}\log(\max H/\min H)>9\cdot10^{-9} .
\]
This proves Theorem~\ref{th:osc}. \hfill$\square$

In particular $I(x)=\lim_{j\to\infty}-2^{-j}\log f(-x-ja)$, identifying it with the rate in \cite[Theorem~2]{left}. Each fixed derivative has the same double-log correction, since $\log s=O(x)$ and $I(x)$ grows exponentially. This rules out the constant in \cite[(1.8)]{fhleft} at every fixed order. More directly, if $\Lambda(s)/s-b\log s$ were constant, its Legendre transform would be a constant multiple of $e^{x/b}$. Thus the coefficient of $s$ in the transform ansatz itself must vary with the phase. The conclusions concern the limiting distribution throughout.
\section{Curvature and extensions}\label{sec:extensions}
We return to $m=2e^t/t$ at positive tilts. The same contour estimates give quantitative versions of the right-tail formulas discussed in \cite[Remarks~1.4(b,c) and 2.2]{fh}. Theorem~1.3 and Proposition~2.1 of that paper give rigorous upper bounds. Here we derive the equivalents in its (1.17), (1.18) and (2.4), with the common constant $C=C_*$ specified by a convergent limit.
\subsection{A sharp right-tail curvature estimate}
Use $t\to+\infty$, $m=2e^t/t$, $a_t=1-1/t$ and $b_t=1-2/t+2/t^2$. Write $\phi_a$ for the centered normal density of variance $a$. Then
\begin{equation}\label{eq:qedge}
 \sqrt m\,p_t(\mu(t)+\sqrt m\,u)
 =\phi_{a_t}(u)-\frac{b_t}{6\sqrt m}\phi_{a_t}'''(u)+O(t/m),
\end{equation}
uniformly on the real line, also after one or two differentiations in $u$.

Indeed \eqref{eq:W} gives $L_t=m+O(t)$ by the real split formula, since $J(v)=O(1+|\log v|)$ up to one. Retaining the dependence on $m$ in the proof of \eqref{eq:mainode} gives
$\mathcal E=O(t y H_0(q))$. Indeed the integral $m\int_0^1v|J(v)|W(v)e^{11v}\dd v$ is $O(t/m)$ and the remaining terms satisfy this bound on $\mathcal E$ as well. For each fixed $N>0$, \eqref{eq:highpos} similarly improves to
$|C(t,y)|=O_N(e^{-Nt}h(y))$ for $y\ge1.875$. Use the barrier $e^{N(T-t)}h(y)$ for a sufficiently large $T$, valid up to $T$ by the global bound $h$. In the same first-contact argument the integral with $e^{Nv}-1$ in place of $e^{2v}-1$ is $O_N(1/m)=o(t^{-2})$. The other errors remain exponentially small in $m$ and the contraction is of order at least $t^{-2}$.

Now set $G_0=\exp(-a_t q^2/2-\ii b_t q^3/(6\sqrt m))$. For $0\le q\le1.875\sqrt m$, Taylor expansion of $\rho=\E e^{\ii y(1-P/t)}$ through degree two yields
\[
 \frac{\ii L_t}{\sqrt m}(\rho-1)
 =-a_tq-\frac{\ii b_t q^2}{2\sqrt m}+O((tq+q^3)/m).
\]
The third absolute moment of $1-P/t$ is bounded uniformly. Apply variation of constants to $G-G_0$ with the exact homogeneous coefficient on the left above, using its damping from Section~\ref{sec:right}. Thus
\[
 |G-G_0|\le \frac{Ct}m\int_0^q e^{-.225(q^2-v^2)}
 \big((v+v^3)e^{-a_tv^2/2}+v H_0(v)\big)\dd v .
\]
The integral of this bound against $(1+q^2)\dd q$ is $O(t/m)$, because
$\int_v^\infty(1+q^2)e^{-.225(q^2-v^2)}\dd q=O(1+v)$ and $\int_0^\infty(v+v^2)H_0(v)\dd v<\infty$.
Above the cutoff the stronger high-frequency estimate with $N=3$ gives an integral $O(m^{3/2}e^{-3t})$. Linearizing the cubic phase of $G_0$ costs $O(1/m)$ in the same weighted norm. Fourier inversion proves \eqref{eq:qedge}.

For $x=\mu(t)$ the logarithmic slope and curvature consequently satisfy
\[
 (\log f)'(x)=-t-\frac{b_t}{2m a_t^2}+O(t/m^{3/2}),\qquad
 -(\log f)''(x)=\frac1{m a_t}+O(t/m^2).
\]
In particular $x=m+O(t)$, and with $w>1$ defined by $2e^w/w=x$ we have $t-w=O(w/x)$. Hence
\[
 -(\log f)''(x)=\frac{1}{x(1-1/w)}+O\!\left(\frac{\log x}{x^2}\right).
\]
This excludes every strictly positive uniform lower bound on the negative log-curvature.
\subsection{Higher derivatives}
In fact \eqref{eq:qedge} holds after any fixed number of differentiations in $u$. To control large frequencies put
\[
 M_k(T)=\sup_{0\le s\le T,\ y\ge0}(1+y)^k|C(s,y)|.
\]
For $y\ge1$, multiply \eqref{eq:horizontal} by $(1+y)^k$. The horizontal term is bounded by $2T M_{k-1}(T)$. Split the vertical integral in half, use the global bound $h$ for the factor at the smaller frequency and $M_{k-1}(T)$ for the other factor. The result is bounded by $2^{k+1}M_{k-1}(T)\int_0^\infty h$, using $(1+y)/|z|\le2$ and $2K(s/2)\le K(s)$. At $s=0$ use continuity. Thus $M_k(T)=O_k((1+T)^k)$ by induction. Taking geometric means with the strengthened high-frequency bound shows that the integrals over $y\ge1.875$ with any fixed polynomial weight are $O_N(e^{-Nt})$ for every $N$.

Here is a bootstrap for $y\le1.875$. With $B=t/m$ and $q=y\sqrt m$, for each fixed integer $j\ge0$ there exists $c_j>0$ such that
\[
 |C|+\frac{|D|}{my}=O_j(e^{-c_jq^2}+B^j H_0(q)).
\]
At zero use continuous extension. The case $j=0$ is \eqref{eq:bootstrap}. Given the result at $j$, on $t-1\le s\le t$ we have $m(s)\ge m/e$ and $s/m(s)\le eB$. The same estimates in \eqref{eq:mainode} therefore yield
\[
 |\mathcal E|\le C_j my B(e^{-c_j q^2/e}+B^j H_0(q)).
\]
Here the envelope estimate for $H_0$ is unchanged and the exponentially small remainder for $v\ge1$ is absorbed by the second term. Variation of constants in $q$ proves the bound on $C$ at $j+1$, taking $c_{j+1}<\min(c_j/e,.225)$. For the power term use
\[
 \int_0^q e^{-.225(q^2-v^2)}v H_0(v)\dd v=O(H_0(q)),
\]
by splitting at $q/2$. The equation for $D$ then gives its bound as well. Now choose $j>k+2$ in the improved error estimate. In the proof of \eqref{eq:qedge} one can integrate with weight $1+q^k$, since
$B^j\int_0^{1.875\sqrt m}(1+q^k)H_0(q)\dd q=O_k(1)$ and the other error terms have Gaussian decay.

By Leibniz's rule at $x=\mu(t)$, for each fixed $k$,
\[
 \frac{(-1)^k f^{(k)}(x)}{t^k f(x)}
 =1+\frac{k b_t}{2m a_t^2 t}
     -\binom{k}{2}\frac{1}{m a_t t^2}
     +O_k(m^{-3/2}).
\]
In particular the signs eventually alternate at every fixed order on the right.
\subsection{A refinement of the saddle-point approximation}
The real split formula also evaluates the next terms of the transform explicitly. Put $\eta=2\log2+2\gamma-1$ and $J_0(t)=\int_1^t 2e^v\,dv/v$. We have
\[
 \mu(t)=m-2t-\eta-1/t+O(t^2/m),\qquad
 K(t)=J_0(t)-t^2-\eta t-\log t+C_*+O(t^2/m)
\]
for a finite real constant $C_*$. To see this, write $r=mv$ in the identity for $L_t$. For $0<v\le .1$, $\mu(t-v)=m(t-v)+O(t)$ and $|m(t-v)-m|\le mv$. Integrating the logarithmic derivative of $F$ and expanding $\log F(v)$ at zero gives
\[
 \log W(v)=-r+O((r^2+r(t+|\log r|))/m).
\]
By \eqref{eq:W} the difference $|W(v)-e^{-r}|$ is bounded by $e^{-.86r}$ times the error bound in this formula. Since $J(v)=2+2\log v+O(v)$, the contribution of replacing $W$ by $e^{-r}$ and $J(v)$ by $2+2\log v$ in $m\int_0^{.1}J(v)W(v)\dd v$ is $O(t^2/m)$. The discarded tails and endpoint terms are exponentially small in $m$. Thus
$L_t=m+2-2\gamma-2\log m+O(t^2/m)$ by the exponential integral of $\log r$. This gives the asserted formula for $\mu$. The error is integrable from $t$ to infinity with integral $O(t^2/m)$, proving the claim about $K$.

With $A=e^{C_*}/(2\sqrt\pi)$ and $w$ as above, it follows that
\[
 f(x)=\frac{A}{\sqrt{1-1/w}}\,
 \exp\!\left(J_0(w)-wx-w^2-(\eta+\tfrac12)w-\tfrac12\log w\right)
 \left(1+O(w^2/x)\right).
\]
Indeed \eqref{eq:qedge} at zero gives $f(x)=e^{K(t)-tx}(2\pi m a_t)^{-1/2}(1+O(t/m))$. Replacing $t$ by $w$ in the exponent costs $O(w^2/x)$ since $J_0'(w)=x$, $J_0''(s)=O(x)$ between $t$ and $w$, and $t-w=O(w/x)$. The corresponding relative loss in the prefactor is $O(w/x)$. Finally
$\Pr(Z>x)=f(x)t^{-1}(1+O(1/(mt)))$. For this last estimate write $f(x+v)/f(x)=e^{-tv}p_t(x+v)/p_t(x)$. The normalized tilted density in \eqref{eq:qedge} has value bounded below at zero, derivative $O(m^{-1/2})$ there and bounded second derivative everywhere. Its ratio at displacement $v/\sqrt m$ differs from one by $O((v+v^2)/m)$, which integrates against the exponential as claimed.

Since $w=\log x+\log\log x-\log2+o(1)$ and $J_0(w)\sim 2e^w/w=x$, the derivative estimate of the preceding subsection gives, for each fixed $k\ge0$,
\[
 (-1)^k f^{(k)}(x)=\exp\{-x\log x-x\log\log x+(1+\log2)x+o(x)\}.
\]
This proves the right-hand prediction \cite[(1.9)]{fhleft}. Combining the eventual signs on both sides with analyticity \cite[Corollary~2]{Zacharovas} also shows that every fixed derivative has only finitely many real zeros.

\subsection{Curvature on the scale of the tilted variance}
Let $r=-(\log f)''$. Then
\[
 \lim_{t\to\pm\infty} K''(t)r(\mu(t))=1,\qquad
 0<\inf_{t\in\R} K''(t)r(\mu(t))\le
 \sup_{t\in\R}K''(t)r(\mu(t))<\infty .
\]
At positive infinity the differential equation with error $O(tyH_0)$, divided by $\ii y$ at zero, gives $K''(t)=ma_t+O(t)$. On the left the moment convergence gives $\mu(-s)=-\Lambda'(s)+o(s^{-1/2})$ and $sK''(-s)=v(s)+o(1)$. The local limit with two derivatives therefore applies at the tilted mean as well. Continuity and strict positivity settle the remaining compact interval. In particular $r$ tends to infinity on the left and to zero on the right.

\subsection{Sums and changes of measure}
Every finite sum of independent nonzero affine rescalings of exponentially tilted copies has strictly negative log-density curvature everywhere. In particular each such sum has a unique mode. Shifts, nonzero scalings and tilts preserve the curvature sign directly. For convolution let $p,q$ be two input densities and use the conditional density proportional to $p(y)q(x-y)$. The logarithmic derivative of $p*q$ is the mean of $(\log p)'(y)$ under this law. Differentiating in $x$ gives the covariance of $(\log p)'(y)$ and $(\log q)'(x-y)$. This is strictly negative by the independent-copy covariance formula, since the former strictly decreases and the latter strictly increases. All differentiations and product expectations are justified by bounded integrable first derivatives, initially by the tail estimates and then by convolution. Induction proves the assertion.

\subsection{What carries over to Dirichlet splits}
Consider an independent splitting recursion
\[
 Y\stackrel d=\sum_{i=1}^d U_i Y_i+c+\beta\sum_{i=1}^d U_i\log U_i,\qquad
 (U_1,\ldots,U_d)\sim\operatorname{Dirichlet}(\alpha,\ldots,\alpha),
\]
with $d\ge2$, $\alpha,\beta,c>0$, copies $Y_i$ and all real exponential moments. Put $\psi_Y(z)=\E e^{zY}$, $k_Y(s)=\log\psi_Y(-s)$, $C_d=\Gamma(d\alpha)/\Gamma(\alpha)^d$ and
$A_Y(s)=s^{\alpha-1-\beta s}\psi_Y(-s)$. The change of variables $r_i=sU_i$ in the simplex integral gives the exact identity
\[
 s^{(d-1)\alpha}A_Y(s)=C_d e^{-cs}A_Y^{*d}(s).
\]
Thus for the law proportional to $e^{us}A_Y(s)$, weighting its density by $s^{(d-1)\alpha}$ and normalizing gives a sum of $d$ independent variables from the family at $u-c$, whenever the integrals exist.

Here is a conditional extension with explicit assumptions. Take $\alpha=1/(d-1)$ and assume for some $\delta>0$ and all sufficiently large $s$ that
\[
 \delta\le sk_Y''(s)\le\beta-\delta,\qquad
 |\psi_Y(-s+\ii q\sqrt s)|/\psi_Y(-s)\le C(1+|q|)^{-4}\quad(q\in\R).
\]
Then with $a_d=\beta\log d-c$ there is a smooth strictly convex rate $I_d$ with $I_d'>0$, $a_d>0$ and $I_d(x+a_d)=d I_d(x)$. For $s=I_d'(x)$, $v=s/I_d''(x)$ the density satisfies
\[
 f_Y(-x)\sim
 \frac{d^{d\alpha^2}C_d^{-\alpha}}{2\pi}
 \sqrt{\frac{\beta-v}{v}}\ s e^{-I_d(x)},\quad
 \Pr(Y\le-x)\sim f_Y(-x)/s,\quad
 -(\log f_Y)''(-x)\sim s/v .
\]

Indeed $B_Y=-\log A_Y$ has $sB_Y''(s)=\beta-sk_Y''(s)+(\alpha-1)/s$ bounded above and away from zero for large $s$. This ensures convergence of the dual integral and the same moment estimates about the large solution $B_Y'(R)=u$. The omitted fixed interval $[0,s_0]$ contributes at most $e^{us_0}\int_0^{s_0}A_Y$ before normalization, exponentially negligible by comparison with $[s_0+1,s_0+2]$ even with any fixed power of $R$, since $\log R=O(u)$ and one may take the comparison interval arbitrarily far out. This also handles a possible integrable singularity at zero. With $W,L,m$ defined for $A_Y$, one now has $W'=C_d W(u-c)^d$. The series for $L_\infty$ subtracts
$\sum_{j\ge1}d^{-j}\log(m(u+jc)/C_d)$ from $L(u)$. The same derivative estimates and geometric sums apply, replacing $2^u$ by $d^{u/c}$. In particular, with $s=L_\infty'(u)$,
\[
 L-L_\infty=\alpha\log(s/C_d)+d\alpha^2\log d+O(1/s).
\]
The dual normal limit holds locally about $s$ by the same equicontinuity argument. Put $\Lambda=\beta s\log s-us+L_\infty(u)$, so $\Lambda(ds)=d\Lambda(s)+da_d s$. The log moment generating function calculation now includes the extra term $(1-\alpha)\log(1+z/\sqrt s)=o(1)$ and gives $v=s\Lambda''(s)=\beta-s/L_\infty''(u)$ between $\delta$ and $\beta-\delta$. Hence $a_d=\Lambda'(ds)-\Lambda'(s)>0$ and $I_d=\Lambda^*$ is defined everywhere. At zero the dual density gives
\[
 e^{k_Y(s)}\sim d^{d\alpha^2} C_d^{-\alpha}
 \frac{\sqrt s\, e^{\Lambda(s)}}{\sqrt{2\pi L_\infty''(u)/s}}.
\]
The assumed Fourier majorant allows inversion with two derivatives, giving the three assertions. The assumptions concern the tails. Global log-concavity and nonconstancy of the periodic correction for other split laws require separate arguments.

\section{Computation and provenance}
The complete verifier, run instructions and recorded comparisons are available at the fixed revision in \cite{code}. From \file{papers/shape/}, run \file{bash verify/run.sh}. The driver regenerates the moment and transform tables in a temporary directory. The calculation uses C++17 with FLINT, GMP and OpenMP, followed by Python with python-flint. In the reference run, the C++ programs used FLINT 3.4.0 and the Python interface used FLINT 3.6.0. Only the interval comparisons decide the inequalities. Decimal diagnostics in the output are for inspection. The proof depends on the implementation and the arithmetic libraries.

OpenAI Codex generated proof arguments and manuscript text and assisted with the literature search, implementation, numerical verification and internal audits. The computational checks do not constitute formal verification of the analytic arguments.

\end{document}